\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[width=158mm,hcentering,top=28mm,bottom=29mm,headsep=6mm]{geometry}
\usepackage{amssymb,tikz}
\usepackage{microtype}
\usepackage{hyperref}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{blueink}{RGB}{23,69,101}
\definecolor{greenink}{RGB}{0,103,92}
\definecolor{pale}{RGB}{234,241,247}
\newcommand{\N}{\mathbb N}
\newcommand{\MSO}{\mathsf{MSO}}
\newcommand{\Th}{\operatorname{Th}_{\MSO}}
\newcommand{\True}{\mathsf{True}_{2}}
\newcommand{\ttred}{\leq_{\mathrm{tt}}}
\newcommand{\tteq}{\equiv_{\mathrm{tt}}}
\newcommand{\mred}{\leq_{\mathrm{m}}}
\newcommand{\meq}{\equiv_{\mathrm{m}}}

\newcommand{\Reach}{\mathsf{Reach}}
\newcommand{\Grid}{\mathcal G}

\newcommand{\Sphere}{\operatorname{S}}

\hypersetup{
  colorlinks=true,linkcolor=blueink,citecolor=blueink,urlcolor=blueink,
  pdftitle={A Sharp Growth Threshold for Monadic Second-Order Logic on Automatic Graphs},pdfauthor={Yutong Zhang},
  pdfsubject={Monadic second-order logic and computability on automatic graphs},
  pdfkeywords={Automatic graphs, monadic second-order logic, growth, computability, interpretations},pdflang={en-US},bookmarksnumbered=true
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\title[Growth and Monadic Second-Order Logic on Automatic Graphs]{A Sharp Growth Threshold for\\ Monadic Second-Order Logic on Automatic Graphs}
\author[Y. Zhang]{Yutong Zhang}
\address{School of Mathematics, Sichuan University, Chengdu, China}
\email{\href{mailto:yutongzhang@stu.scu.edu.cn}{yutongzhang@stu.scu.edu.cn}}

\urladdr{\href{https://orcid.org/0009-0000-1220-0702}{0009-0000-1220-0702}}
\keywords{Automatic graphs, monadic second-order logic, growth, computability, interpretations}

\begin{document}
\begin{abstract}
How sparse can an automatic graph be if its monadic second-order theory computes full second-order arithmetic?
At linear ball growth, two Turing jumps suffice for connected graphs and three for arbitrary graphs. Both bounds are tight on forests of maximum degree three.
For every nondecreasing unbounded computable function $f$, we construct a connected planar word-automatic graph of maximum degree three whose radius-$r$ balls have size at most $r f(r)$ for all sufficiently large $r$ and whose monadic second-order theory is many-one equivalent to true second-order arithmetic.
The upper bounds use finite regions separated by small spheres. The construction replaces grid edges by finite computations and connects every unused configuration into a single ray.
\end{abstract}
\maketitle

\section{Introduction}

In a word-automatic graph, a finite automaton checks whether two words name adjacent vertices. How much can a set of vertices encode if every ball in that graph is small? Consider two ways of using a set. On a path it can mark positions in an infinite word. On a grid it can record a binary relation on the natural numbers. The distinction survives substantial changes to the metric. In particular, subdividing the edges of a grid can make its balls small while preserving access to both coordinates.

We study simple undirected graphs in the signature consisting of adjacency alone. Write
\[
    B_G(v,r)=\{w\mid \operatorname{dist}_G(v,w)\le r\},\qquad
    g_G(r)=\sup_{v\in V(G)} |B_G(v,r)|.
\]
All radii are nonnegative integers. We use full monadic second-order semantics, so a set variable ranges over \emph{all} subsets of the domain. We write $\Th(G)$ for the set of codes of true sentences and $\True$ for truth in $(\N,+,\times)$ with full quantification over sets of natural numbers. Pairing codes relations of any finite arity by sets of numbers.

The question we pose is whether \emph{linear growth is the exact threshold for an arithmetic upper bound on the entire theory}. There are two quantifiers in this formulation. The bound on the size of balls must hold at every centre. Above the threshold, one fixed graph for each growth allowance must support all the sentences of second-order arithmetic. A construction that changes the graph for each sentence would leave the second requirement open.

\begin{theorem}\label{th:main}
The following statements hold for word-automatic graphs.
\begin{enumerate}
\item If $\liminf_{r\to\infty}g_G(r)/r<\infty$, then
\[
  \Th(G)\ttred 0''' \qquad\text{and, if $G$ is connected,}\qquad
  \Th(G)\ttred 0''.
\]
There is a connected tree of linear growth attaining the second bound and a forest of linear growth attaining the first, in each case up to truth-table equivalence and with maximum degree three.
\item Given a program for any total nondecreasing unbounded $f\colon\N\to\N$, one can effectively construct a connected planar word-automatic graph $G_f$ of maximum degree three with
\[
    g_{G_f}(r)\le r f(r)\quad\text{for all sufficiently large }r,
    \qquad \Th(G_f)\meq\True.
\]
The same parameter-free interpretation of the directed quadrant grid works for every $f$.
\end{enumerate}
\end{theorem}

Here $0''$ and $0'''$ are the second and third jumps of the empty set. A truth-table reduction prepares a finite list of oracle questions and a Boolean function of their answers before receiving any answer. A many-one reduction transforms a single instance into one equivalent instance. In particular, the first part gives arithmetic bounds even for sentences with arbitrarily many alternating set quantifiers. The second part reaches every finite level of the analytical hierarchy in a single graph. In fact the graph interprets every computably presented relational structure of finite signature, as we show in Corollary~\ref{cor:univ}. Every countable graph with a computable presentation admits the converse reduction to $\True$ by interpreting its domain and adjacency in arithmetic.

For example, the theorem allows $f(r)=\max(1,\log^* r)$, where the iterated logarithm counts the binary logarithms needed to reach a value at most one. It also permits any computable nondecreasing unbounded function below that example. Maximum degree three is optimal for the second part, since balls of radius $r$ in a graph of maximum degree two contain at most $2r+1$ vertices.

\paragraph{Where the threshold comes from.}
A component with at most $Cr$ vertices in balls of arbitrarily large radii has infinitely many distance layers of size at most a fixed constant. Cutting there produces a sequence of finite graphs. Even when the pieces have unbounded size, any given sentence needs only finitely many descriptions of the pieces and their interfaces. An automaton on the resulting infinite word gives the two-jump bound. In a disconnected graph we also need to ask how many components have a given description. This accounts for the third jump.

For the converse, an arbitrary computable sequence of edge lengths need not have a regular presentation. We use a machine that spends a prescribed minimum amount of time on each edge. The automatic presentation includes configurations unrelated to the intended computations. These configurations matter both for connectedness and for the supremum defining $g_G$. We arrange for \emph{every} computation component to be a finite path. A second copy turns each such path into a path with both ends named by its source. We can then wire the required paths into the grid and the remaining paths into a ray, using only regular relations.

\paragraph{Relation to earlier results.}
Campbell et al.~\cite[Theorems 1 and 19]{campbell} prove that linear growth bounds treewidth and that any finite graph of bounded degree can be subdivided to meet a suitable superlinear growth bound. Their subdivision length may depend on the size of the entire finite graph. In our infinite grid a uniform subdivision still has quadratic growth. We have to vary the lengths over a single graph and recognize the resulting adjacency relation by a finite automaton.

Kuske and Lohrey~\cite[Lemmas 3.11 and 3.12, Theorem 4.4]{kl} use subdivisions and machine configurations to study growth and the complexity of first-order logic on automatic structures. Their first-order lower bound already holds at linear growth. The set quantifiers here allow a sentence to follow an arbitrarily long subdivided edge. Our upper bound instead uses repeated separators and the automata theory of infinite words. The composition argument is a special case of the method of monadic composition~\cite{shelah}. We give it explicitly to track the number of nonadaptive oracle queries. Work on computable words~\cite{words} studies how the choice of the word affects the decidability of its monadic theory.

Configuration graphs and reversible computation are standard tools in automatic structures~\cite{bennett,knrs,natural}. A particularly close construction is the automatic comb of Kuske and Lohrey~\cite[Lemma 4.5]{ends}. They arrange the sources of a computation graph along a spine. Long paths attached to nearby points on a spine can put quadratically many vertices in one ball. We place the unused paths \emph{in series}, so the whole unused part contributes at most one ray. The same operation gives the matching connected example at linear growth.

\section{Presentations and computability}\label{sec:basic}

A word-automatic presentation consists of a regular language of unique vertex names and a synchronous automaton for adjacency. A synchronous automaton reads the convolution of its input words, padding shorter tracks on the right with a fresh symbol. We use finite tags and tuples of words, represented by their canonical convolutions. Regular relations are closed effectively under Boolean operations and projection, including removal of trailing padding. Hence a first-order definition using automatic relations gives an automatic relation~\cite{knrs}. These observations also apply to the intermediate directed graphs and finite sets of unary labels used in the constructions.

Call a graph \emph{effectively locally finite} if its vertex names form a decidable set and the complete finite list of neighbours of each vertex is computable. A locally finite word-automatic graph has this property. Fixing one input of the adjacency automaton gives a regular language for the neighbours. After removing states outside all accepting paths, the automaton for a finite language has no cycle consuming a letter, and one can enumerate the entire language. Breadth-first search then computes every finite ball, including its induced edges.

We use the standard correspondence between the jumps and the arithmetical hierarchy~\cite{soare}. In particular, $0''$ decides all predicates $\forall i\,\exists j\,R(e,i,j)$ with computable $R$, and $0'''$ decides those with one additional leading existential block. Complete sets for these levels can be chosen with computable matrices. We allow an oracle query to be negated in a truth table. We take $\N=\{0,1,\ldots\}$. All reductions between theories use effective encodings of formulas. Ill-formed inputs can be sent to a fixed false sentence.

\section{From small spheres to infinite words}\label{sec:upper}

We first isolate the geometric hypothesis needed in each component. Write $\Sphere(v,r)$ for the vertices at distance exactly $r$ from $v$. If the liminf in Theorem~\ref{th:main} is finite, fix a positive integer $k$ strictly larger than that liminf. For each $v$ there are infinitely many $r$ satisfying
\begin{equation}\label{eq:cut}
        |\Sphere(v,r)|\le k .
\end{equation}
Otherwise all sufficiently late spheres would contain at least $k+1$ vertices, giving $|B_G(v,r)|\ge (k+1)(r-O(1))$. Finite components satisfy~\eqref{eq:cut} with empty spheres. In the upper bounds for a fixed graph we can include $k$ in the reduction. The construction is uniform when $k$ and the neighbour algorithm are supplied.

\subsection{A finite description of a piece}

We spell out the composition step for two types of partitions. In the first, disjoint pieces $P_0,P_1,\ldots$ are indexed by $(\N,<)$, with edges only within a piece or between consecutive pieces. There is a fixed bound on the number of named boundary vertices, or \emph{ports}, in a piece. A port can be absent. The index carries a finite label giving the pairs of ports joined from $P_i$ to $P_{i+1}$. In the second, pieces are arbitrary disjoint components, with a pure set of indices and no ports. Empty pieces are allowed.

\begin{lemma}\label{lem:composition}
For either partition, a graph $\MSO$ sentence can be transformed effectively into an $\MSO$ sentence on the index structure with finitely many unary colours. Each colour is defined by a local $\MSO$ sentence on a piece with its ports. For finite pieces the colour is computable from the piece. The translated sentence has the same truth value as the original one.
\end{lemma}
\begin{proof}
Represent each first-order variable by a singleton set, with the singleton test imposed when the variable is quantified. After replacing universal quantification by negated existential quantification, we can work with set variables and the following atoms.
\[
   X\subseteq Y,\qquad |X|=1,\qquad
   \exists x\in X\,\exists y\in Y\ E(x,y).
\]
Equality uses two inclusions. Membership of the element coded by a singleton uses inclusion as well.

For a list of $m$ sets on a piece, the rank-zero colour records all local inclusions, all edge atoms, the sizes of the sets truncated at two, and for each port its presence and its membership in the sets. For $q+1$ record the rank-$q$ colour and the set of all rank-$q$ colours obtainable by adding one further local set. More precisely, if $\bar X$ denotes the restrictions to $P$, put
\[
 c_{q+1}(P,\bar X)=
 \bigl(c_q(P,\bar X),\
      \{c_q(P,\bar X,Y)\mid Y\subseteq P\}\bigr).
\]
Only finitely many formal colours occur for given $q,m$ and port bound. A defining formula for a colour tests its first entry and, for each possible extension colour, asserts existence or nonexistence of a realizing local set according to its second entry. This recursion uses no test of whether an abstract colour has a model.

At rank zero, inclusion must hold at every index. A singleton has size one at exactly one index and zero elsewhere. An edge atom is witnessed internally or by a recorded port pair at consecutive indices, in either orientation. These are first-order tests on the coloured index structure. For Boolean combinations use the corresponding Boolean operations and project higher colours to lower ones when necessary.

For $\exists Y\,\psi$ introduce one monadic predicate on the indices for each candidate extension colour. Require these predicates to partition the indices and each chosen colour to belong to the extension set at that index. Evaluate the translation of $\psi$ in these predicates. Any global choice of $Y$ gives such a partition. Conversely, for each piece choose a realizing subset. Their union realizes exactly the selected colours because pieces are disjoint. This proves the assertion by induction on the number of nested set quantifiers.
\end{proof}

\subsection{The cost of a connected component}

\begin{lemma}\label{lem:component}
Let $G$ be effectively locally finite with maximum degree $\Delta<\infty$. Suppose~\eqref{eq:cut} holds infinitely often at $v$. Given $k,\Delta$ as bounds, the theory of the component of $v$ is truth-table reducible to $0''$, uniformly in $v$.
\end{lemma}
\begin{proof}
Find successively the radii $r_0<r_1<\cdots$ satisfying~\eqref{eq:cut} by enumerating successive spheres. Put
\[
  P_0=B_G(v,r_0),\qquad
  P_{i+1}=B_G(v,r_{i+1})\setminus B_G(v,r_i).
\]
Record the outer sphere $\Sphere(v,r_i)$ of $P_i$ as right ports. The left ports in $P_{i+1}$ are the vertices of $\Sphere(v,r_i+1)$. Every such vertex has a neighbour in $\Sphere(v,r_i)$, so there are at most $k\Delta$ left ports. Enumerate ports in a fixed computable order. One vertex may serve in both lists. An edge changes distance from $v$ by at most one. These lists thus include both endpoints of every edge between pieces.

By Lemma~\ref{lem:composition}, each sentence gives a sentence about a computable infinite word. The word contains the colours of the finite pieces and the cross-edge masks. After a finite component ends the word continues with empty pieces. Effectively convert the sentence to a deterministic Muller automaton on words~\cite{thomas,words}. Its unique run $(s_i)_{i\in\N}$ on our word is computable. For each automaton state $s$ ask whether
\[
             \forall m\ \exists i\ge m\quad s_i=s .
\]
These finitely many $\Pi^0_2$ tests give the set of states visited infinitely often. The Muller family is a Boolean table on this set. The reduction computes both the queries and the table before receiving any oracle answer.
\end{proof}

\subsection{How many components of each kind exist?}

\begin{lemma}\label{lem:count}
For a set with finitely many unary colours forming a partition, truth of an $\MSO$ sentence reduces effectively to finitely many threshold tests on the cardinality of each colour class.
\end{lemma}
\begin{proof}
Use singleton sets for individuals. With $q$ set quantifiers left along the longest branch of the formula, keep the counts of all cells of the partition, refined by membership in the sets selected so far, truncated at $2^{q+1}$. At $q=0$ we can evaluate inclusion and singleton tests. An additional choice of a set splits each cell into two. Put $t=2^q$. For a parent count below $2t$ enumerate all splits of its exact size and truncate the two counts at $t$. For a count at least $2t$, the possible truncated pairs are precisely
\[
        (a,t),\quad(t,a)\quad(0\le a<t),\qquad(t,t).
\]
The rule holds for infinite cells too. Splits of different cells can be chosen independently. Induction, with negation handled by complementation, proves the lemma.
\end{proof}

\begin{proposition}\label{prop:upper}
Under the growth assumption in part 1 of Theorem~\ref{th:main}, the two stated upper bounds hold for every effectively locally finite graph of bounded degree.
\end{proposition}
\begin{proof}
For the connected case use Lemma~\ref{lem:component}, taking any vertex. The empty graph can be handled directly. In general apply Lemma~\ref{lem:composition} to the partition into components and then Lemma~\ref{lem:count}. Let $\chi$ define a component colour and let $a>0$ be a threshold. The test is
\begin{equation}\label{eq:count}
 \exists v_1,\ldots,v_a\in V(G)\quad
 \left(\bigwedge_{i<j}\neg\Reach(v_i,v_j)
 \ \land\ \bigwedge_{i=1}^{a} (G[v_i]\models\chi)\right),
\end{equation}
where $G[v]$ denotes the whole component of $v$. Reachability is computably enumerable by search for a finite path. For fixed vertices the matrix is decidable in $0''$ by Lemma~\ref{lem:component}, with the same $k,\Delta$ for every vertex. Thus~\eqref{eq:count} is a $\Sigma^0_3$ query. All thresholds and component sentences are available before the queries are answered. This gives the truth-table bound.
\end{proof}

\section{Finite computation paths in an automatic presentation}\label{sec:paths}

A path can record the result of a test, or it can keep two vertices far apart. For both purposes we need to recognize the endpoints using finite automata. We also need to account for every configuration admitted by the regular domain.

\begin{lemma}\label{lem:path}
Let $I$ be a regular language of tuples of unary natural numbers with finite tags. For each $p\in I$ let a total algorithm request a finite word over a fixed finite alphabet and a minimum running time $t(p)\in\N$. One can effectively construct a word-automatic directed graph with the following properties.
\begin{enumerate}
\item It is a disjoint union of finite directed paths, possibly including singletons. Its sources and sinks are regular sets.
\item There is a regular set of designated sources $s(p)$, one for each $p\in I$. The map $p\mapsto s(p)$ is synchronous. The path from $s(p)$ has at least $t(p)$ edges. After erasing blanks, its vertex labels spell the requested word.
\item The other sources form an infinite regular set. No path from one of them intersects a designated path.
\end{enumerate}
\end{lemma}
\begin{proof}
Use a deterministic finite-control machine with finitely many natural-number registers. Increment, zero test and guarded decrement suffice for computability. For instance, a stack of symbols in $\{1,\ldots,b-1\}$ can be stored as a base-$b$ integer with the top as least significant digit. Repeated transfers through scratch registers implement multiplication by $b$, addition of a digit and division with remainder. Two stacks simulate a tape.

\paragraph{Stopping from arbitrary configurations.}
Keep an immutable copy of $p$, a trial bound $B$, a remaining fuel register and a finite vector of work registers. At the start of a trial clear the work and fuel registers individually by guarded decrements. Increase $B$ by one. Copy the input registers and $B$ into zero work registers and the zero fuel register, respectively. Such copies are synchronous on unary tracks and injective on the specified zero domain.

Simulate the algorithm for at most $B$ instructions, consuming a unit of fuel per instruction. Compute the output as a stack and perform a countdown of $t(p)$ unit steps. Failure to finish before fuel runs out leads to a new trial with no output. On success enter a separate output routine that pops one digit at a time and stops at zero. The stack is prepared with the first output digit on top. On arbitrary data a zero digit may be treated as a blank. To pop, clear a scratch register, drain the stack code one unit at a time, increment the scratch register on every $b$th decrement and then transfer the scratch register back by unit steps. Keep the remainder in finite control. From any state inside this routine the current clearing, division or transfer finishes, and every subsequent complete pop strictly decreases a positive stack code.

From any control state in a trial, a finite clearing phase or a fuel-limited simulation must finish, unless a missing guard stops it first. After the first complete reset all unsuccessful trials are genuine simulations on $p$ with increasing bounds. Totality on $I$ implies eventual success. Use a separate initial control with no incoming machine instruction. The designated initial registers other than $p$ are all zero.

\paragraph{Unique predecessors.}
Refine the finite instruction alphabet so that each instruction is injective on its guarded domain. The unit updates and tests already have this property. Copy instructions have the zero guards just specified. Distinguish every source and target control and every test outcome. Store the history as a separate word, appending the chosen instruction at each step, as in reversible simulation~\cite{bennett}. Given a successor, the last symbol identifies the inverse partial operation and the preceding history. Each configuration has at most one predecessor and at most one successor. Backwards paths are finite because the history shortens. Forward paths are finite by the preceding argument, which did not read the history.

\paragraph{Automaticity.}
Use finite control tags, unary registers and arbitrary history strings. Guards, unit changes, copying to empty registers and appending a fixed symbol are synchronous. Their finite union describes the edge relation. Dedicated output states give regular letter predicates. The designated sources have initial control, canonical input data and empty history. Sources and sinks are first-order definable. Add a disjoint regular family of isolated vertices with a fresh tag to guarantee infinitely many other sources. The degree bounds and finiteness in both directions give the required path decomposition.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.96cm,y=1cm,font=\small]
\tikzset{pt/.style={circle,fill=blueink,inner sep=1.9pt},seg/.style={line width=.7pt,blueink},br/.style={line width=1pt,greenink}}
\foreach \y/\tag in {1.14/{0},0/{1}}{
  \foreach \x in {0,1.02,2.04,4.10,5.12}{\node[pt] at (\x,\y) {};}
  \draw[seg] (0,\y)--(2.04,\y) (4.10,\y)--(5.12,\y);
  \draw[densely dotted,blueink] (2.04,\y)--(4.10,\y);
  \node[left] at (-.1,\y) {$s^{\tag}$};
  \node[right] at (5.27,\y) {$t^{\tag}$};
}
\draw[br] (5.12,0)--(5.12,1.14);
\node[align=center,blueink] at (2.54,1.6) {Two copies of one path};
\node[greenink] at (5.88,.56) {join};
\draw[gray!45] (6.63,-.28)--(6.63,1.88);
\foreach \x/\txt in {7.34/1,9.29/2,11.24/3}{
  \draw[seg] (\x,1.05)--(\x,0.1)--++(1.15,0)--++(0,.95);
  \node[pt] at (\x,1.05) {};
  \node[pt] at (\x+1.15,1.05) {};
  \node at (\x+.575,.55) {$s_{\txt}$};
}
\draw[br] (8.49,1.05)--(9.29,1.05) (10.44,1.05)--(11.24,1.05);
\draw[densely dotted,greenink] (12.39,1.05)--(13.05,1.05);
\node[align=center,blueink] at (9.95,1.6) {Paths in source order};
\end{tikzpicture}
\caption{Joining the two copies of each sink $t$ makes the copies of its source $s$ the endpoints. At right each U-shaped line denotes one resulting path. We link successive paths at their source copies, without computing which sink belongs to which source.}
\label{fig:paths}
\end{figure}

\begin{lemma}\label{lem:series}
In the graph of Lemma~\ref{lem:path}, each directed path of length $\ell$ can be replaced automatically by an undirected path of length $2\ell+1$ between two copies of its source. For an infinite regular subset of the sources, the corresponding new paths can be joined automatically into one ray.
\end{lemma}
\begin{proof}
Take two disjoint copies, forget directions and join the two copies of each sink by an edge. An original path from $s$ to $t$ is now traversed from $s^0$ to $t^0$, then to $t^1$ and back to $s^1$. This includes the case $s=t$. Order the selected sources by length and then lexicographically. This order is synchronous, and its successor on the selected set is first-order definable using the order and the set. Add an edge from $s^1$ to $(s')^0$ for each such successor pair $(s,s')$. Every source has only finitely many predecessors in the order. Since every path is finite, the result is a ray starting at the copy with tag zero of the least selected source. See Figure~\ref{fig:paths}.
\end{proof}

\section{Why two and three jumps are necessary}\label{sec:lower}

We describe two graphs using labelled rays and then remove every label. Fix computable predicates $R_2,R_3$ such that
\begin{align*}
 d\in A_2 &\iff \forall i\,\exists j\ R_2(d,i,j),\\
 d\in A_3 &\iff \exists e\,\forall i\,\exists j\ R_3(d,e,i,j)
\end{align*}
define a $\Pi^0_2$-complete and a $\Sigma^0_3$-complete set respectively. For the first predicate write $a=d$, and for the second write $a=(d,e)$. For either choice of $R$ define
\[
 L(a,s)=\max\{m\le s\mid \forall i<m\ \exists j\le s\ R(a,i,j)\},
 \qquad L(a,-1)=0 .
\]
Each value is computable and $L(a,s)$ is nondecreasing in $s$. Call stage $s$ successful if $L(a,s)>L(a,s-1)$. A failed requirement $i$ bounds $L$ by $i$ forever. If every requirement has a witness, any finite list of them is witnessed by some stage. Hence
\begin{equation}\label{eq:stages}
       \forall i\,\exists j\ R(a,i,j)
       \iff \text{infinitely many stages for $a$ are successful}.
\end{equation}

Apply Lemma~\ref{lem:path} to the inputs $(a,s)$, requesting the word
\[
     \mathsf{tick}^{\,d}\ \mathsf{yes}
     \qquad\text{or}\qquad
     \mathsf{tick}^{\,d}\ \mathsf{no}
\]
according to success or failure. To exclude output from a path with an undesignated source, use a fresh symbol $\mathsf{begin}$ on designated sources in copy zero. Keep the output letters only in copy zero. Mark \emph{every} sink in copy zero with $\mathsf{end}$, arranging a final blank stopping state strictly after output and a blank initial state strictly before output on designated paths. Use a finite product of tags if necessary.

\begin{lemma}\label{lem:records}
On an oriented ray formed by joining paths as in Lemma~\ref{lem:series}, an $\MSO$ formula with parameter $d$ built into its syntax can recognize precisely the designated source positions of successful records for $d$.
\end{lemma}
\begin{proof}
Test $\mathsf{begin}$ and look up to the first following $\mathsf{end}$. This segment is the original forward computation from the designated source. Require a $\mathsf{yes}$ position and exactly $d$ positions labelled $\mathsf{tick}$ strictly inside. Counting a fixed $d$ uses $d$ distinct variables and a universal exclusion of any other tick. No condition on an unintended output outside the interval can affect this test. On a ray with the endpoint distinguished, the order is monadically definable. A vertex $x$ is at or before $y$ if $x=y$ or removing $x$ separates $y$ from the endpoint, counting removal of the endpoint itself as separation. Connectivity inside a vertex set is definable by requiring all subsets closed under its induced adjacency and containing the first vertex to contain the second.
\end{proof}

\begin{proposition}\label{prop:sharp}
There is a connected word-automatic tree $T$ with $\Th(T)\tteq 0''$ and a word-automatic forest $F$ with $\Th(F)\tteq 0'''$. Both are unlabelled, of maximum degree three and of linear growth.
\end{proposition}
\begin{proof}
For $T$, use $R_2$ and join \emph{all} sources in the order of Lemma~\ref{lem:series}. Each $(d,s)$ occurs exactly once as a designated input. By~\eqref{eq:stages}, $d\in A_2$ exactly when every position on the ray has a strictly later successful record for $d$.

For $F$, use $R_3$. For each $(d,e)$ form one ray by joining the designated source copies for stages $s$ and $s+1$ in the manner of Lemma~\ref{lem:series}. This matching is synchronous because the source encoding is synchronous and successor on unary integers is regular. Join all other paths into one extra ray using that lemma. The extra ray contains no $\mathsf{begin}$. Now $d\in A_3$ exactly when there exists a ray on which every position has a strictly later successful record for $d$. The sentence chooses the endpoint, restricting quantifiers to its component.

It remains to recover the labels in plain graphs. Give each possible label, including blank, a distinct integer from $1$ to $h$. At each ray vertex attach a pendant path of its label length, measured in edges. At the initial vertex attach one further pendant path of length $h+1$. The ray vertices are exactly the vertices of degree three, and their induced graph is the old disjoint union of rays. The initial vertex of each ray has only one neighbour in that induced graph. A length-$i$ pendant is first-order recognizable by a simple path to a leaf with internal vertices of degree two. These bounded decorations are automatic since ray starts and labels are regular. Projecting any vertex to its ray vertex never increases distance. Each fibre has size at most $2h+2$, so a ball contains at most $(2r+1)(2h+2)$ vertices.

The resulting sentences yield $A_2\mred\Th(T)$ and $A_3\mred\Th(F)$. A truth-table reduction can negate the answer to a query, so the $\Pi^0_2$ lower bound suffices for $0''$. Proposition~\ref{prop:upper} supplies both reverse bounds.
\end{proof}

\section{An automatic grid with long edges}\label{sec:grid}

We now use the computation paths for distance. Let
\[
     \Grid=(\N^2,E_{\mathrm h},E_{\mathrm v})
\]
have directed edges from $(i,j)$ to $(i+1,j)$ and $(i,j+1)$, respectively. The construction below represents the grid vertices by small finite paths. Every grid edge becomes a separate path between them. The length depends on its location, and the dependence may be arbitrarily expensive to compute.

\subsection{Choosing the delays}

Given the function $f$ from Theorem~\ref{th:main}, define
\[
   h(r)=\left\lfloor{f(r)}/{100}\right\rfloor,\qquad
   \rho(i,j)=\frac{(i+j)(i+j+1)}{2}+j .
\]
The map $\rho$ enumerates the grid bijectively by diagonals. For an undirected grid edge with endpoints $p,q$ choose the delay
\begin{equation}\label{eq:delay}
 t(p,q)= 3+\min\{s\in\N\mid h(s)>\max(\rho(p),\rho(q))\}.
\end{equation}
A search computes this number because $f$ is unbounded. Monotonicity gives the implication
\begin{equation}\label{eq:far}
    \rho(p)\ge h(r)\ \ \Longrightarrow\ \ t(p,q)>r
    \quad\text{for every neighbour }q\text{ of }p .
\end{equation}
The automata for the graph will never have to compare $\rho(p)$ to $h(r)$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth]
\tikzset{p/.style={circle,fill=blueink,inner sep=2.7pt},wall/.style={line width=1.1pt,blueink},side/.style={greenink,line width=.85pt}}
\foreach \x/\t in {0/E,1.1/N,2.2/W,3.3/S}{
\node[p] at (\x,0) {};
\node[above=2pt] at (\x,0) {$\mathsf{\t}$};
\draw[side] (\x,0)--(\x,-.65);
\draw[side,densely dotted] (\x,-.65)--(\x,-1.05);
}
\draw[wall] (0,0)--(3.3,0);
\draw (-.56,0)--(0,0) (3.3,0)--(4.42,0);
\foreach \x in {-.56,3.86,4.42}\fill (\x,0) circle (1.55pt);
\node[blueink] at (1.75,.96) {One grid vertex};
\node[greenink] at (1.65,-1.36) {Four external connections};
\draw[gray!50] (5.1,-1.55)--(5.1,1.3);
\foreach \x in {6,8.8,11.6}{
  \foreach \y in {0,-1.02}{\draw[wall,rounded corners=2pt,fill=pale] (\x-.34,\y-.19) rectangle (\x+.34,\y+.19);}
  \draw[side] (\x,-.19)--(\x,-.83);
}
\foreach \y in {0,-1.02}{
 \foreach \x in {6,8.8}{
   \draw[side] (\x+.34,\y)--++(.52,0);
   \draw[side,densely dotted] (\x+.86,\y)--++(1.08,0);
   \draw[side] (\x+1.94,\y)--++(.52,0);
 }
}
\node[blueink] at (8.8,.96) {A subdivision of the quadrant};
\node[greenink] at (8.8,.48) {One finite computation per edge};
\draw[side] (6,-1.21)--(6,-1.49)--(5.53,-1.49);
\draw[side,densely dotted] (5.53,-1.49)--(5.2,-1.49);
\node[anchor=west,greenink] at (6.17,-1.49) {Ray of unused paths};
\end{tikzpicture}
\caption{The four degree-three vertices representing a grid point are ordered by a leaf at one end and a two-edge pendant at the other. The drawing at right contracts each four-vertex path to a box and omits boundary pendants. Edge lengths need not be uniform.}
\label{fig:grid}
\end{figure}

\subsection{The graph and its automatic presentation}

At every $p\in\N^2$ make a path with four vertices in the order
\[
      \mathsf E_p,\ \mathsf N_p,\ \mathsf W_p,\ \mathsf S_p .
\]
Attach one leaf to $\mathsf E_p$ and a pendant of length two to $\mathsf S_p$. Each of the four vertices has one remaining incident edge to be specified. The order agrees with the cyclic order of directions in the plane.

Index the positive horizontal and vertical edges by $(i,j,\delta)$ with unary coordinates and $\delta\in\{\mathrm h,\mathrm v\}$. Apply Lemma~\ref{lem:path} with empty output and delay~\eqref{eq:delay}, then join sink copies as in Lemma~\ref{lem:series}. For the designated path of a horizontal edge $p\to q$, attach its source copy zero to $\mathsf E_p$ and source copy one to $\mathsf W_q$. For a vertical edge use $\mathsf N_p$ and $\mathsf S_q$ respectively. All attachments are single edges. In particular the full path for an edge whose original computation takes $\ell$ steps has length $2\ell+3$.

Join the paths of all undesignated sources into one ray by Lemma~\ref{lem:series}. Attach the first vertex of the ray to $\mathsf S_{(0,0)}$. Every still missing west or south connection on the boundary is filled with a pendant of length three. This completes the graph $G_f$ in Figure~\ref{fig:grid}.

\begin{lemma}\label{lem:graph}
The graph $G_f$ is connected, planar and word-automatic. Its vertices of degree three induce exactly the disjoint four-vertex paths above. All other vertices have degree one or two.
\end{lemma}
\begin{proof}
Every computation path is used exactly once, either in a grid edge or in the attached ray. The grid is connected. The degree assertions follow by counting the three incident edges at each of the four vertices and observing that the interiors of different edge paths are disjoint. For a planar drawing take disjoint small discs around the grid points. Within each disc place the four vertices along an arc in cyclic order, route their connections outwards and draw the two short pendants inside the arc. The ray at the origin can be drawn outside the quadrant. Each grid edge has only finitely many subdivision vertices.

For automaticity use separate tags for the four vertices, finite pendant positions and the two copies of machine configurations. Grid successor and the boundary tests use only unary successor and zero tests. To attach a designated source, match its input to the edge index using the synchronous source relation. All remaining edges are those of Lemma~\ref{lem:series} or finite tagged decorations. This description is effective in a program for $f$ and uses no test of whether a configuration was reached from a designated source.
\end{proof}

\subsection{Counting all balls}

\begin{lemma}\label{lem:growth}
For $r\ge1$ every ball of radius $r$ in $G_f$ contains at most
\[
       4(h(r)+1) +\bigl(6(h(r)+1)+1\bigr)(2r+1)
\]
vertices. In particular $g_{G_f}(r)\le r f(r)$ eventually.
\end{lemma}
\begin{proof}
A ball meets at most $h(r)$ four-vertex paths indexed by points $p$ of rank $\rho(p)<h(r)$. It cannot meet two distinct four-vertex paths of higher rank. Indeed, if it did, a shortest path between the two chosen vertices would have length at most $2r$. To leave the first grid point for another one, it must traverse a whole grid edge path. For the last point it must do so again, unless these are the same edge. By~\eqref{eq:far} even a single grid edge path incident with a higher-rank point has length $2\ell+3>2r$. The ray and the pendants give no alternative route.

Let $m\le h(r)+1$ be the number of four-vertex paths met. Remove all degree-three vertices. What remains is a union of finite paths and a ray. Each of the $m$ paths of degree-three vertices has at most six incidences with these components. A shortest path from the centre to a vertex of a remaining component either stays in the component of the centre or enters its final component through one of these incidences. In the first case at most $2r+1$ positions are possible. For each incidence in the second case the final subpath covers at most $2r+1$ possible positions as well. This argument also covers centres in the middle of very long edges and balls meeting no degree-three vertex. Adding $4m$ proves the bound. For $r\ge1$ it is at most
\[
      (22h(r)+25)r\le (0.22 f(r)+25)r .
\]
The last expression is at most $r f(r)$ for all sufficiently large $r$.
\end{proof}

\section{Recovering arithmetic from adjacency}\label{sec:interpretation}

For a definable vertex set $D$, write $\Reach_D(x,y)$ for connectivity in the induced graph on $D$. One formula for it is
\[
 x\in D\land y\in D\land
 \forall X\left[
   \left(x\in X\land
   \forall u,v\,((u\in X\cap D\land v\in D\land E(u,v))\to v\in X)\right)
   \to y\in X\right].
\]
If no path exists, the set reachable from $x$ in $D$ refutes the universal statement. The same formula with a directed relation in place of adjacency defines reflexive transitive closure.

\begin{lemma}\label{lem:interpret}
There are fixed parameter-free $\MSO$ formulas defining a copy of $\Grid$ in every $G_f$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:graph}, the degree-three vertices induce four-vertex paths. Exactly one endpoint of each is adjacent to a leaf. This is $\mathsf E_p$, which we take as the representative of $p$. The three other ports are defined by their distances $1,2,3$ from that endpoint within the degree-three subgraph.

For distinct degree-three vertices $a,b$ let $J(a,b)$ say that they have neighbours $x,y$ of degree at most two with $\Reach_D(x,y)$, where $D$ consists of all vertices of degree at most two. A pendant and the unused ray each meet only one degree-three vertex. Every other component of $D$ between two such vertices is the interior of precisely one grid edge. Consequently
\[
 \begin{aligned}
 E_{\mathrm h}(p,q)&\iff J(\mathsf E_p,\mathsf W_q),\\
 E_{\mathrm v}(p,q)&\iff J(\mathsf N_p,\mathsf S_q).
 \end{aligned}
\]
Here the variables for $p,q$ range over the representatives. The port names are recovered inside the unlabelled graph and do not refer to the automatic presentation.
\end{proof}

\begin{lemma}\label{lem:arithmetic}
$\True\mred\Th(\Grid)$.
\end{lemma}
\begin{proof}
Use the horizontal axis, the points with no vertical predecessor, as the number domain. The origin is the point with neither predecessor, and $E_{\mathrm h}$ on the axis gives successor. Let $H^*,V^*$ be the directed closures of the two relations. The composition of one horizontal and one vertical step defines a diagonal step. Its directed closure $D^*$ satisfies
\[
 D^*((i,j),(i',j'))\iff\exists t\in\N\quad i'=i+t\ \land\ j'=j+t .
\]
For axis points $a,b$ use the formula
\[
  \mathsf{Cell}(a,b,p)\iff
  V^*(a,p)\land
  \exists q\bigl(V^*(b,q)\land D^*(0,q)\land
       (H^*(p,q)\lor H^*(q,p))\bigr).
\]
Identifying axis points with their first coordinates, $q=(b,b)$ and the unique $p$ is $(a,b)$. Addition now has the definition
\[
 \mathsf{Add}(a,b,c)\iff\exists p\,
       \bigl(\mathsf{Cell}(c,b,p)\land D^*(a,p)\bigr).
\]
A monadic variable $X$ on grid points can represent an arbitrary binary relation on numbers. Write $X(i,j)$ for $\exists p\,(\mathsf{Cell}(i,j,p)\land p\in X)$. To define $\mathsf{Mult}(a,b,c)$ require a set $X$ satisfying the following conditions, with all displayed number variables on the axis.
\begin{align*}
    &X(0,0)\land X(b,c),\\
    &\forall i\ \exists!j\ X(i,j),\\
    &\forall i,i',j\ \bigl((X(i,j)\land E_{\mathrm h}(i,i'))\to
      \exists j'\,(\mathsf{Add}(j,a,j')\land X(i',j'))\bigr).
\end{align*}
Induction gives $X(i,j)$ exactly when $j=ia$. The set $\{(i,ia)\mid i\in\N\}$ witnesses the converse. Thus $c=ab$. Relativize each number quantifier to the axis and each arithmetic set quantifier to subsets of the axis. The formulas above give an effective truth-preserving translation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Propositions~\ref{prop:upper} and~\ref{prop:sharp} prove the first part. For the second, Lemmas~\ref{lem:graph} and~\ref{lem:growth} give the presentation and the metric bound. Lemmas~\ref{lem:interpret} and~\ref{lem:arithmetic} give the lower reduction. For the reverse reduction code finite words by natural numbers. The domain test and the edge automaton are computable predicates, hence arithmetically definable. Restrict individual quantifiers to valid codes and set quantifiers to subsets of the valid codes. This sends each graph sentence to an equivalent sentence of second-order arithmetic.
\end{proof}

\begin{corollary}\label{cor:univ}
For each $f$ in Theorem~\ref{th:main}, every computably presented structure of finite relational signature has an effective, parameter-free, one-dimensional $\MSO$ interpretation in the same graph $G_f$.
\end{corollary}
\begin{proof}
Use natural numbers as the codes of elements. A machine deciding a relation accepts a tuple exactly when there exists a finite accepting computation on its codes. Arithmetic expresses this predicate by quantifying over a code of a finite sequence and checking the initial configuration, adjacent steps and final state~\cite{soare}. Apply this construction to the domain and to each basic relation. Lemmas~\ref{lem:interpret} and~\ref{lem:arithmetic} then translate these formulas using one axis vertex per code. The graph stays fixed when the programs for the relations change.
\end{proof}

\section{The order of the quantifiers}\label{sec:rates}

The graph in the main theorem depends on the growth allowance. This dependence is essential even if the desired theory is only required to exceed the third jump.

\begin{proposition}\label{prop:rates}
For every bounded-degree word-automatic graph $G$ with $\Th(G)\not\leq_{\mathrm{tt}} 0'''$ there is a nondecreasing unbounded computable $f\colon\N\to\N$ such that $g_G(r)$ is not $O(r f(r))$.
\end{proposition}
\begin{proof}
For fixed $r,m$ a first-order sentence asks whether some centre has $m$ distinct vertices at distance at most $r$. One can express this distance bound using a finite disjunction of path formulas. Automaticity decides the sentence. Increasing $m$ until the first negative answer computes $g_G(r)$, since bounded degree makes this search finite.

By Theorem~\ref{th:main}, $g_G(r)/r$ tends to infinity. Starting with $r_0=0$, choose $r_j$ for $j\ge1$ to be the first $r>r_{j-1}$ with $g_G(r)\ge j^2r$. Put $f(r)=\max(\{1\}\cup\{j\mid r_j\le r\})$. The sequence is strictly increasing, so this definition is computable by searching up to the first term exceeding $r$. At $r_j$ the ratio $g_G(r_j)/(r_j f(r_j))$ is at least $j$.
\end{proof}

The result gives a boundary for growth \emph{allowances}. It leaves room for very different theories at the same superlinear rate. One question is whether an effective rate of divergence is necessary for a prescribed upper bound. More precisely, suppose $b$ is computable and $b(r)/r\to\infty$, but no computable nondecreasing unbounded function is eventually below $b(r)/r$. Can a word-automatic graph of eventual growth at most $b$ still interpret the grid? The search in~\eqref{eq:delay} uses monotonicity to rule out later dips.

\section*{Use of generative AI}
GPT-6.3 Astra provided the proof. The author revised and formalized it.

\end{document}